\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{xurl}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Separated Euclidean distances in five dimensions},pdfauthor={John Tripodo},pdfsubject={Erdos problem 670: fixed-dimensional separated distances},pdfkeywords={separated distances, Euclidean geometry, Singer difference sets, fixed grids}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\title{Separated Euclidean distances in five dimensions}
\author{John Tripodo}
\date{\footnotesize
  \href{https://orcid.org/0009-0006-9180-4953}{ORCID 0009-0006-9180-4953}
  \quad\textperiodcentered\quad
  \textcopyright\ 2026 John Tripodo\quad\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\begin{abstract}
For every sufficiently large integer $n$, we construct $n$ points in $\R^5$ with diameter less than $0.85182n^2$. Every distance between distinct points exceeds one, and the lengths of any two distinct unordered edges differ by more than one. This strengthens the earlier 29-dimensional counterexample to the fixed-dimensional form of Erd\H{o}s problem 670. The proof places two arcs in orthogonal planes, then perturbs their coordinates so that mixed edges follow a common increasing function of distinct integer labels. A second choice of parameters gives diameter at most $0.85369n^2$ on the coordinate lattice of mesh $10^{-6}$ and at most $0.996n^2$ on the lattice of mesh $1/27$. The two lattice results also have Lean 4 proofs. The $0.85182$ bound is established by the written proof and exact rational estimates.
\end{abstract}
\section{Introduction and statements}
Call a finite set $A\subset\R^d$ separated if $\abs{\|a-b\|-\|u-v\|}\ge1$ whenever $\{a,b\}$ and $\{u,v\}$ are distinct unordered two-element subsets of $A$. For $n=\abs A\ge3$, every distance is at least one: compare the two edges from a third vertex to the endpoints of any edge and apply the reverse triangle inequality. Thus counting gives $\diam A\ge\binom n2$. Erd\H{o}s problem 670 asks for a stronger asymptotic coefficient of one. In the fixed-dimensional interpretation, for each fixed $d$ and each $\epsilon>0$, all sufficiently large separated $n$-point sets in $\R^d$ would have diameter at least $(1-\epsilon)n^2$ \cite{erdos,fc}. The threshold may depend on $d$ and $\epsilon$.

The conjecture holds on the line \cite{erdos}. Ho \cite{ho} gave a counterexample to the dimension-free formulation using Singer difference sets, with diameter at most $(1-1/\pi^2+o(1))n^2$ in dimension $n^2-n$ along prime-power sizes $n=q+1$. The earlier fixed-dimensional construction of the present author \cite{tripodo} gives diameter below $0.998n^2$ in dimension 29 along an unbounded sequence of cardinalities, and below $0.999n^2$ in that dimension for every $n\ge 400000$. That work also approaches the counting coefficient in a dimension depending on the desired tolerance. Google DeepMind's Formal Conjectures project records the dimension-29 disproof and links its Lean formalization \cite{fc,palomar}. The following result lowers both the dimension and the diameter coefficient of the dimension-29 construction.

\begin{theorem}\label{thm:strong}
For every sufficiently large integer $n$ there is $A\subset\R^5$ of cardinality $n$ with $\diam A<0.85182n^2$, with every nonzero pair distance greater than one and with the distances of distinct unordered two-element subsets separated strictly by more than one.
\end{theorem}
\begin{theorem}\label{thm:grid}
For every sufficiently large integer $n$, there exists an $n$-point set $A\subset (10^{-6}\Z)^5$ with $\diam A\le0.85369n^2$. There also exists an $n$-point set $B\subset ((1/27)\Z)^5$ with $\diam B\le0.996n^2$. In each set, all distances between distinct points exceed one, and the distances of any two distinct unordered two-element subsets differ in absolute value by more than one.
\end{theorem}
The isometric inclusion $\R^5\hookrightarrow\R^d$ gives counterexamples in every fixed dimension $d\ge5$. Both theorems have written proofs below. The Lean formalization establishes the two bounds of Theorem~\ref{thm:grid}.

\paragraph{Construction.} A single Singer difference set supplies marks for both arcs. Within either arc the leading term of a length is its planar chord, so the distinct positive differences of the original marks provide distinct integer labels across both arcs. Mixed edges require a different mechanism. Orthogonality makes the unperturbed mixed distance independent of the first arc's angular coordinate. A small exponential displacement then encodes the rank on that arc. On the second arc, a small displacement aligns each row of mixed distances to an integer start, and clipping leaves enough space between rows whose starts have the same residue modulo the rank step. The resulting integer labels feed one common increasing length profile. The two profiles have uniform physical errors tending to zero and slopes exceeding one; their length ranges are separated at scale $n^2$.

Section~\ref{sec:ruler} selects the marks. Section~\ref{sec:geometry} constructs the coordinates and proves the two length estimates. Sections~\ref{sec:constants} and \ref{sec:grid} set the parameters, pass to the prescribed cardinality, and obtain the fixed grids.

\section{A common ruler with shaped density}\label{sec:ruler}
For a prime $q$, put $k=q+1$ and $M=q^2+q+1=k^2-k+1$. Singer's construction \cite{singer} gives a set of $k$ residues modulo $M$ such that each nonzero residue is represented exactly once as an ordered difference. Indeed, take the one-dimensional subspaces of a two-dimensional $\mathbb F_q$-subspace $V$ of $\mathbb F_{q^3}$ in the cyclic quotient $\mathbb F_{q^3}^\times/\mathbb F_q^\times$. For a nonidentity coset represented by $x$, $V\cap xV$ is one-dimensional: equality of the planes would make $V$ invariant under $\mathbb F_q[x]=\mathbb F_{q^3}$, which is impossible for a proper nonzero subspace. The intersection line has the form $\mathbb F_q u=x\mathbb F_q v$ with $u,v\in V\setminus\{0\}$, giving precisely one ordered representation of the coset of $x$ in the quotient group, or one ordered difference in additive notation. In particular, all positive ordinary differences of the representatives in $\{0,\ldots,M-1\}$ are distinct, including across disjoint subsets of one translate.

Every cyclic interval of $\ell$ consecutive residues contains $k\ell/M+O(\sqrt{k}\log M)$ marks, uniformly in the translate and interval. To see this, take the unnormalized discrete Fourier transform. The squared modulus of the set's transform at each nontrivial character is $k-1$ by the ordered-difference property. The geometric-series estimate for the transform of an interval at frequency $r\ne0$ is $M/(2\min(r,M-r))$. Fourier inversion and the harmonic-sum bound give the assertion. Choose a nonnegative bound $E_*=O(\sqrt{k}\log M)$ for the absolute discrepancy of every such interval. All asymptotic estimates below are as $k\to\infty$, with the real seed parameters and $J$ held fixed.

Fix $m=\lfloor k^{1/100}\rfloor$ and $T=\lfloor k^{4/5}\rfloor$. Let $t$ denote an ordinary mark divided by $M$. Split the marks into the weak half $[0,1/2)$ and the strong half $[1/2,1)$. Let $W_0$ be a smooth chart on a neighborhood of $[1/2,1]$ with derivative bounded below there by a positive constant. Fix $\beta>0$ and an integer $J\ge4$. Partition the range of the strong half into consecutive half-open bins of length $b=\beta m/(Jk)$, with a possibly shorter last bin. If a bin contains $X_i$ strong marks, retain exactly $\min(X_i,\lfloor m/J\rfloor)$ of them (for definiteness, the smallest ordinary marks). Retain every weak mark at this stage. Then delete the lower endpoint of every original positive ordinary difference at most $T$, irrespective of its half. At most $T$ marks are deleted in the latter step. Rank the survivors within each half in increasing order, starting at zero.

\begin{lemma}\label{lem:clip}
There exists one common translation for which the total number $N$ of survivors satisfies
\[
 N/k\ge\nu-o(1),\qquad \nu=\tfrac12+\int_{1/2}^1\min\{1,W_0'(t)/\beta\}\,dt.
\]
For every translation the number $K$ of weak survivors is $\le k/2+O(E_*+1)$. Two strong survivors at $t_1<t_2$ whose ranks differ by $m$ satisfy $W_0(t_2)-W_0(t_1)$ greater than $(1-3/J)\beta m/k$.
\end{lemma}
\begin{proof}
Choose the common translation uniformly. A bin whose inverse image in $t$ has length $\ell_i$ contains $M\ell_i+O(1)$ possible residue positions. Its random mark count $X_i$ has mean $\mu_i=k\ell_i+O(k/M)=O(m)$. Each position is included with probability $k/M$. For distinct positions the Singer property gives joint inclusion probability $1/M\le(k/M)^2$, so the indicators have nonpositive covariances and $\operatorname{Var}(X_i)\le\mu_i$. The map $x\mapsto\min(x,s)$ is 1-Lipschitz for $s=\lfloor m/J\rfloor$; hence $\mathbb E\min(X_i,s)\ge\min(\mu_i,s)-\sqrt{\mu_i}$. Summing over $O(k/m)$ bins costs $O(k/\sqrt m)$ in fluctuations and $O(k/m)$ in rounding. For a full bin, $\int_{W_0^{-1}(\text{bin }i)} W_0' dt=b$, so
\[
 \min(k\ell_i,m/J)\ge k\int_{W_0^{-1}(\text{bin }i)}\min(1,W_0'/\beta)\,dt.
\]
This follows from the fact that the integral of a pointwise minimum is at most the minimum of the two integrals; the same inequality holds in the shorter terminal bin. Add the expected weak count $k/2+O(k/M)$, choose a translation attaining at least the expectation, and subtract at most $T=o(k)$ deletions. The weak count bound follows from applying interval discrepancy before deletion. An interval of chart width at most $(J-3)b$ meets at most $J-1$ bins, even counting both partially touched endpoints. It thus contains at most $(J-1)\lfloor m/J\rfloor<m$ surviving marks. Two survivors at rank difference $m$ span $m+1$ survivors, including their endpoints, so their chart separation must exceed that width.
\end{proof}

\begin{lemma}\label{lem:weak}
For two weak survivors with original positive difference $d$ and rank difference $r$, uniformly over all such pairs,
\[
 d>T,\qquad r/d\le1/T,\qquad m^2\abs{\frac{r^2}{d}-\frac{k^2d}{M^2}}=o(1).
\]
\end{lemma}
\begin{proof}
The short-difference deletion ensures that all consecutive retained marks differ by more than $T$; summing the $r$ consecutive differences gives the first two assertions. If the smaller endpoint is the integer mark $a_0$, the interval $[a_0,a_0+d)$ contains exactly $r$ surviving weak marks. Clipping removes only strong marks and the subsequent deletion removes at most $T$ marks in total. Interval discrepancy therefore gives $kd/M-E_*-T\le r\le kd/M+E_*$. If $d\le k^{4/3}$, bound the two nonnegative terms inside the absolute value separately by $d/T^2$ and $k^2d/M^2$; multiplication by $m^2$ makes both $o(1)$. For larger $d$ the positive excess is at most $2kE_*/M+E_*^2/d$ and the negative excess is at most $2k(E_*+T)/M$, using $u^2-\max(0,u-v)^2\le2uv$ for nonnegative $u,v$. Again multiplication by $m^2$ gives $o(1)$, with constants independent of the pair.
\end{proof}

\section{Five coordinates and a common nonlinear register}\label{sec:geometry}
We describe the construction for either row of constants in Table~\ref{tab:seeds}. All terminating decimals are exact rationals. Let $\lambda=\gamma/h$, and on the fixed extended interval $I=(0.495,1.005)$ define
\begin{align*}
 \theta(t)&=\phi+\omega(t-3/4),& E_c&=2R^2+P^2+C^2,\\
 E(t)&=E_c+2RP\sin\theta(t),& S_0(t)&=E(t)/2,\\
 g(t)&=\lambda(E(t)+h^2)/2,& W_0'(t)&=S_0'(t)/g(t),\qquad W_0(3/4)=0.
\end{align*}
Here $C,h,\gamma$ are positive. For both seeds $\abs{\theta(t)}<1$ on the closure of $I$ (it suffices to check the two endpoints). Also $E(t)\ge R^2+(R-P)^2+C^2>0$ and $S_0'(t)=RP\omega\cos\theta(t)>0$ there. Compactness therefore bounds $E,S_0',g$ uniformly away from zero. The chart meets the hypotheses of Lemma~\ref{lem:clip}.

For a weak survivor of rank $s$ and mark $t$, set $x=ms/k^2$ and define
\begin{align*}
 y(x)&=P(1-e^{\lambda x}),\\
 z(x)&=\sqrt{(E_c+h^2)e^{\lambda x}-h^2-2R^2-P^2e^{2\lambda x}},\\
 U(t,s)&=(R\cos(\omega t),R\sin(\omega t),0,y(x),z(x)).
\end{align*}
The radical at $x=0$ is $C^2>0$, so the positive root and its derivatives through order three are bounded on a fixed neighborhood of zero. Write $a=z'(0)=\lambda(E_c+h^2-2P^2)/(2C)$, $v=\sqrt{(\lambda P)^2+a^2}$, and $D(t)=vmt/k$. The displacement in the fourth coordinate lies in the plane of the other circle and shares one of the five coordinates.

To make the two within-arc length profiles agree, the second arc receives a transverse displacement close to $D(t)$. At the nominal displacement $z_B=D(t)$, the mixed half-square at weak rank zero changes from $S_0(t)$ to $S_0(t)-CD(t)+D(t)^2/2$, and its derivative in $x$ changes from $g(t)$ to $g(t)-aD(t)$. Choose a new chart so that both quantities are reproduced by one function $F$. Put
\[
 u=S_0-CD+D^2/2,\quad G=g-aD,\quad W'=u'/G,\quad W(3/4)=0,\quad F(W(t))=u(t).
\]
As $k\to\infty$, $u'\to S_0'$ and $G\to g$ with error $O(m/k)$, also in every fixed derivative order. Thus $W$ has a smooth inverse on its range for all sufficiently large $k$, and uniformly there
\[
 W'/W_0'=1+O(m/k),\quad F'(W(t))=G(t),\quad
 F''(W(t))=\frac{G'(t)G(t)}{u'(t)}=\lambda g(t)+O(m/k).
\]
The last equality uses $g'=\lambda S_0'$. Derivatives of $F$ through order three are uniformly bounded; $F$ is bounded away from zero. For a strong survivor of rank $j$ at $t$, choose $Z$ to be a nearest integer to $k^2W(t)$ congruent to $j$ modulo $m$, breaking ties toward the smaller integer. Set $w=Z/k^2$ and
\[
 z_B=C-\sqrt{2F(w)-E(t)+C^2},\qquad V(t,j)=(0,0,R\cos\theta(t),R\sin\theta(t)+P,z_B).
\]
The rounding error is at most $m/(2k^2)$. Since $[1/2,1]$ is strictly inside $I$ and $W'$ is bounded below uniformly, the rounded starts, all $w+x$ and the intervening segments are in $W(I)$ eventually. At $w=W(t)$ the radicand is $(C-D(t))^2$ and $C-D(t)>C/2$ eventually. The bounded derivative of $F$ and the rounding bound ensure the radicand is positive at the rounded start as well. The mean value theorem for the square root then gives $z_B=D(t)+O(m/k^2)$. The raw coordinates $U,V$ are all multiplied by $k^2$ to obtain the physical point set.

\subsection{Mixed edges}
With the strong scalar coordinate set to zero, the actual raw half-square of a mixed distance is exactly
\[
 H(t,x)=\frac{(E(t)+h^2)e^{\lambda x}-h^2}{2}.
\]
This follows by expanding the planar contribution $2R^2+(P-y)^2+2R(P-y)\sin\theta$ and adding $z(x)^2$. At $x=0$, $H=S_0$, $H_x=g$ and $H_{xx}=\lambda g$. In the actual layout the raw half-square is
\[
 S=F(w)+H(t,x)-H(t,0)-(z(x)-C)z_B.
\]
The last term is the contribution of the shared scalar coordinate. Uniformly, $z(x)-C=ax+O(x^2)$, $F'(w)=g(t)-aD(t)+O(m/k^2)$ and $F''(w)=\lambda g(t)+O(m/k)$. Using $x=O(m/k)$ and the bounded third derivatives, Taylor's theorem gives
\begin{align*}
 S &=F(w)+(g(t)-aD(t))x+\tfrac12\lambda g(t)x^2\\
 &\qquad+O(xm/k^2+(m/k)x^2+\abs{x}^3)\\
 &=F(w+x)+O(m^3/k^3).
\end{align*}
Both half-squares stay bounded away from zero for large $k$, so the physical distance differs uniformly by $O(m^3/k)=o(1)$ from
\[
 k^2\sqrt{2F((Z+ms)/k^2)}.
\]
The integer keys $Z+ms$ are all distinct. Different strong rank residues yield different key residues modulo $m$. Consecutive strong rows of a given residue have ranks $j$ and $j+m$. Lemma~\ref{lem:clip} and the derivative estimate for $W$ bound their unrounded start difference below by $(1-o(1))(1-3/J)\beta mk$. The two roundings cost at most $m$ in total. If $\kappa>1/2$ is a fixed constant with $(1-3/J)\beta>\kappa$, then $K\le\kappa k$ eventually and the rounded starts differ by more than $mK$. Each row's keys lie between $Z$ and $Z+m(K-1)$, so the full key intervals of a given residue are disjoint. Within one row the weak ranks distinguish the keys.

The derivative of $\sqrt{2F}$ converges uniformly, in the chart coordinate $t$, to
\[
 \frac{g(t)}{\sqrt{E(t)}}=\gamma\frac{E(t)+h^2}{2h\sqrt{E(t)}}\ge\gamma.
\]
The inequality is arithmetic--geometric mean. For any fixed $\rho<\gamma$, all mixed edge differences exceed $\rho$ eventually if we first choose a derivative lower bound strictly between $\rho$ and $\gamma$ and then absorb the uniform $o(1)$ errors at both ends. The raw mixed roots lie between $\sqrt{E(1/2)}-o(1)$ and $\sqrt{E(1)}+o(1)$, since $E$ is increasing.

\subsection{Both native edge families}
For a positive ordinary difference $d$ between two marks in the same half, write
\[
 L_d=k^2J_0(d/M),\quad J_0(u)=2R\sin(\omega u/2),\quad B_d=vmkd/M,\quad Q_d=\sqrt{L_d^2+B_d^2}.
\]
The physical planar chord is $L_d$ in either circle, because the fixed center translation in the strong plane cancels when taking a within-family difference. A weak edge's perpendicular displacement is the vector $(-\lambda P,a)mr$ up to a sign and a vector error $O(m^2)$, by the uniform second-order Taylor bound. A strong edge's perpendicular displacement is $\pm B_d+O(m)$ by the estimate for $z_B$. In both cases the perpendicular directions are genuinely orthogonal to the plane of that edge. Suppose $\min J_0'>1$ on $[0,1/2]$, as certified below. Then $Q_d\ge L_d>d$ for $d>0$ in the relevant range. For a weak edge the error relative to the nominal squared normal norm $B_d^2$ is bounded by a constant times $m^2\abs{r^2-k^2d^2/M^2}+m^3r+m^4$. For a strong edge it is $O(m B_d+m^2)$. The planar squares cancel. Rationalizing the difference of the actual physical length and $Q_d$ divides these bounds by the sum of the two lengths, at least $L_d>d$. Thus the error for a weak edge is bounded by a constant times
\[
 m^2\abs{r^2/d-k^2d/M^2}+m^3r/d+m^4/d=o(1),
\]
and for a strong edge by $O(m^2k/M+m^2/d)=o(1)$. These are uniform by Lemma~\ref{lem:weak}, $d>T$ and the choices of $m,T$. We therefore have one native profile $Q_d$ for both halves. Since $B_d/L_d=O(m/k)$ and $B_d$ is increasing,
\[
 Q'_d\ge L'_d/\sqrt{1+(B_d/L_d)^2},\qquad L'_d=(k^2/M)J_0'(d/M).
\]
This derivative is uniformly bounded below eventually by any fixed constant less than $R\omega\cos(\omega/4)$. By uniqueness of the original positive differences and the uniform $o(1)$ errors, all distinct native edge lengths are mutually more than $\rho$ apart for any fixed $\rho<R\omega\cos(\omega/4)$. Their maximum raw length is at most $J_0(1/2)+o(1)$, and each physical native distance tends uniformly to infinity because $d>T$.

If $J_0(1/2)<\sqrt{E(1/2)}$, the two families have a fixed macroscopic gap and are therefore mutually separated by more than any fixed $\rho$. All individual distances also exceed $\rho$ eventually. The three cases are two mixed edges, two within-arc edges, and one edge of each type. These arguments cover each case regardless of shared endpoints. The positive minimum distance makes the point placement injective. The diameter is at most $(\sqrt{E(1)}+o(1))k^2$.

\section{Numerical parameters and prescribed cardinalities}\label{sec:constants}
\begin{table}[!htbp]
\centering
\caption{Exact rational parameters for the improved written bound (A) and the fixed-grid bound (B).}\label{tab:seeds}
\begin{tabular}{@{}lrr@{}}\toprule
Parameter&A&B\\\midrule
$R$&0.49764&0.49848\\
$P$&0.34083&0.34336\\
$\omega$&2.46051&2.4575\\
$\phi$&$-0.36416$&$-0.36611$\\
$C$&0.0002&0.012\\
$h$&0.66308&0.66459\\
$\gamma$&1.000002&1.002\\
$\beta$&0.500006&0.5016\\
$J$&$10^6$&$10^4$\\\bottomrule
\end{tabular}
\end{table}
Appendix~\ref{app:arithmetic} establishes the following strict inequalities by rational calculation. For A, $\kappa=0.500002$ and $\nu>0.989550749>0.98954$; the native slope exceeds $1.000006$, the mixed slope has limiting lower bound $1.000002$, and
\[
 J_0(1/2)<0.574341<\sqrt{E(1/2)},\qquad \sqrt{E(1)}<0.834086.
\]
All hypotheses above hold, with $\rho=1$. Given $n$, take the first prime $q\ge n/0.98954$. The prime number theorem gives a prime in $[x,(1+\delta)x]$ for all sufficiently large $x$, for each fixed $\delta>0$. Hence the first prime at or above $x$ has ratio to $x$ tending to one, and $k/n\to1/0.98954$. Since $N/k\ge\nu-o(1)$ with $\nu>0.98954$, eventually $N\ge n$. Delete arbitrary surplus points without recomputing any ranks or coordinates. All gap conditions are hereditary. The diameter bound now follows from
\[
 \limsup_{n\to\infty}\frac{\diam A}{n^2}\le\frac{0.834086}{0.98954^2}<0.85182.
\]
This proves Theorem~\ref{thm:strong}.

For B, take $\kappa=0.5005$. The same certificate gives $\nu>0.9894$, native slope greater than $1.00099$, mixed limiting slope at least $1.002$, and
\[
 J_0(1/2)<0.57499<\sqrt{E(1/2)},\qquad \sqrt{E(1)}<0.836137.
\]
Use $\rho=1.00097$. Take the first prime $q\ge n/0.9894$; eventually $k\le(10002/9894)n$ and $N\ge n$. Select an $n$-point subset without recomputing any coordinates. Its physical diameter before rounding is at most $0.836137k^2$. The strict inequality in the raw root bound absorbs the uniform $o(1)$ perturbation. All individual distances and all pair-of-edge gaps exceed $1.00097$.

\section{Fixed grids and integer verification}\label{sec:grid}
Translate a site to the origin, multiply the cloud from seed B by a positive factor $\sigma$, then round every coordinate to the nearest multiple of $1/Q$. The Euclidean displacement per site is at most $\sqrt5/(2Q)\le\varepsilon$. An edge length changes by at most $2\varepsilon$ and a difference of two edge lengths changes by at most $4\varepsilon$. It follows that if $\sigma\rho-4\varepsilon>1$, all strict gaps and minimum distances survive rounding and no vertices merge. The diameter is at most $\sigma\,0.836137(10002/9894)^2n^2+2\varepsilon$. For the choices below, Appendix~\ref{app:arithmetic} certifies $\sigma\rho-4\varepsilon>1$ and a strict slack in the quadratic coefficient. That slack absorbs $2\varepsilon$ for all sufficiently large $n$.
\begin{center}
\begin{tabular}{@{}rrrr@{}}\toprule
$Q$&$\sigma$&$\varepsilon$&target coefficient\\\midrule
$10^6$&0.99904&0.00000112&0.85369\\
$27$&1.165&0.04141&0.996\\\bottomrule
\end{tabular}
\end{center}
This proves Theorem~\ref{thm:grid}. Because the selected $n$-point cloud is translated before rounding, one of its points rounds exactly to the origin. Each integer coordinate numerator is bounded in absolute value by $Q$ times the diameter of the rounded cloud, by comparison with that origin. In particular the integer arrays may be chosen with height $O(n^2)$, using $O(n\log n)$ bits for fixed dimension and denominator.

Given such an array, let $a,b$ be the integer squared numerator lengths of two edges. The strict gap condition is exactly
\[
 \abs{\sqrt a-\sqrt b}>Q
 \quad\Longleftrightarrow\quad a+b>Q^2,\quad (a+b-Q^2)^2>4ab.
\]
Indeed the first squaring gives $a+b-Q^2>2\sqrt{ab}$, whose left-hand side must be positive before the second squaring. Thus the equivalence for general $a,b$ uses the sign guard. Each edge's own length is greater than one precisely when its numerator square exceeds $Q^2$. This minimum-length test also implies the sign guard for every pair of passing edges. Enumerate every unordered edge, sort its squared length, reject duplicates and check the displayed inequality on adjacent entries. This suffices because positive adjacent gaps add along the increasing root sequence. Check diameter by comparing the maximum squared numerator length to $Q^2$ times the square of the asserted cap. All comparisons are rational or integral. The check uses $O(n^2)$ squared-distance computations and $O(n^2\log n)$ integer comparisons for fixed dimension; the bit cost also depends on the numerator size. This procedure verifies a supplied array.

\begin{lemma}\label{lem:generalgrid}
Fix a dimension $d$ and real numbers $0\le c<C_1$. Given any separated $n$-point set, $n\ge3$, of diameter at most $cn^2$, an integer $Q>16\sqrt d(c+1)/(C_1-c)$ suffices for a grid witness of diameter at most $C_1n^2$ with all strict gaps and bounded integer numerators.
\end{lemma}
\begin{proof}
Translate one point to zero and scale by $1+\delta$, where $\delta=(C_1-c)/(2(c+1))$. Round to mesh $1/Q$. With $\varepsilon=\sqrt d/(2Q)$ the displacement estimate above gives $4\varepsilon<\delta$ and $2\varepsilon<(C_1-c)/16$. All original minimum distances and gaps are at least one, so strictness and injectivity follow after scaling and rounding. The diameter is at most $(1+\delta)cn^2+2\varepsilon<C_1n^2$, since $C_1-(1+\delta)c\ge(C_1-c)/2$. Every coordinate numerator is bounded by $QC_1n^2$ by comparison to the rounded origin.
\end{proof}
In particular, in any fixed dimension the existence of arbitrarily large counterexamples at one coefficient $c<1$ is equivalent to the existence of arbitrarily large integer-array certificates at one fixed denominator and one rational coefficient $C_1<1$. For the forward direction choose a rational $C_1$ strictly between $c$ and one and apply the lemma. The reverse direction is immediate by division by the denominator. The equivalence concerns existence with fixed slack in the diameter coefficient.

\section{Formalization and scope}
The Lean 4 development proves the fixed-grid assertions in Theorem~\ref{thm:grid} using seed B, an elementary discrepancy estimate, and a prime-power window derived from the prime number theorem. Its Euclidean endpoints are \texttt{r5\_eventually\_grid\_million} and \texttt{r5\_eventually\_grid\_27} in namespace \texttt{Erdos670.R5Clipped}. The development also proves \texttt{r5\_eventually\_integer\_certificate}, which provides bounded integer arrays satisfying exact squared-distance comparisons. The improved $0.85182$ bound uses seed A and the written argument in Sections~\ref{sec:ruler}--\ref{sec:constants}. The rational checks in the appendix establish the numerical inequalities for that argument.

The proof is asymptotic. For example, a positive bin cap already requires $m\ge J$, hence $k\ge J^{100}$. The estimates then use $m/J\to\infty$ and sufficiently small displacements relative to $C$. We give no explicit onset for either theorem. The results concern dimension five and its isometric embeddings in higher dimensions.

\paragraph{Acknowledgments and disclosure.} The formal development draws on Ho's \href{https://github.com/boonsuan/erdos670}{Singer formalization} and the \href{https://github.com/AlexKontorovich/PrimeNumberTheoremAnd}{\emph{PrimeNumberTheoremAnd} project}. AI assistance was used for mathematical exploration, proof development, Lean formalization, exact arithmetic checks, adversarial review, and manuscript drafting and editing.

\appendix
\section{Exact rational numerical certificates}\label{app:arithmetic}
We record all tests required for the two parameter choices. Put $A_0=E_c+h^2$ and $B_0=2RP$. Then
\[
 W_0'(t)=\frac{B_0\omega h\cos\theta}{\gamma(A_0+B_0\sin\theta)}.
\]
Since $A_0>B_0>0$ and $\abs\theta<1$, this derivative is positive; its derivative has the sign of $-A_0\sin\theta-B_0$. The latter expression is strictly decreasing in $t$, so $W_0'$ is unimodal (or monotone). The minimum on every subinterval is attained at an endpoint. The same calculation certifies regularity on the extended interval; $E(t)>0$ also follows from $2R^2+P^2+C^2-2RP>0$.

For $p=0,1$ and rational $\abs x<1$, define
\[
 T_p(x)=\sum_{j=0}^{15}\frac{(-1)^jx^{2j+p}}{(2j+p)!},\qquad e_p(x)=\frac{\abs x^{32+p}}{(32+p)!}.
\]
The alternating-series remainder encloses cosine ($p=0$) or sine ($p=1$) in $[T_p-e_p,T_p+e_p]$. If $E^-\le E\le E^+$ and $c^-\le\cos\theta\le c^+$ are the resulting enclosures, use $B_0\omega h c^-/(\gamma(E^++h^2))$ for a lower bound on $W_0'$ and the analogous reversed endpoints for an upper bound. Squared comparisons suffice for $\sqrt E$. The row-spacing test is simply $(1-3/J)\beta>\kappa$.

\subsection*{Seed A: five-interval integral}
Use the rational knots
\[
 0.5,\quad0.60139,\quad0.60141,\quad0.95287,\quad0.95289,\quad1.
\]
The enclosure at the second knot lies strictly below $\beta$, at the third and fourth strictly above it, and at the fifth strictly below it. The superlevel set $\{t:W_0'(t)\ge\beta\}$ is an interval. It contains the central interval and misses the two outer intervals. Thus the central interval contributes its full length, the outer two integrate $W_0'/\beta$, and each narrow crossing interval admits a lower bound from its smaller endpoint derivative divided by $\beta$, capped at one.

For an outer interval $[l,r]$, the exact integral is
\[
 \frac{h}{\gamma\beta}\log\frac{E(r)+h^2}{E(l)+h^2}.
\]
Lower-bound the ratio by $(E^+(l)+h^2)^{-1}(E^-(r)+h^2)$, call it $s>1$, and put $z=(s-1)/(s+1)$. The positive series $2\sum_{j=0}^{11}z^{2j+1}/(2j+1)$ is a rational lower bound for $\log s$. Adding the five interval contributions and $1/2$ gives a lower bound greater than $0.989550749328$ (the weaker $0.989550749$ suffices). The resulting ratio $0.834086/0.98954^2$ is less than $0.85182$ by exact cross multiplication. For a second certificate, the directed-sum method described for seed B below also works for seed A with 16384 cells. Using the minimum of consecutive eight- and nine-term Taylor sums as a lower bound (and their maximum as an upper bound), it gives
\[
 \nu\ge\frac{324254721583313}{327680000000000}>0.98954.
\]
The directed sum gives an independent bound using only endpoint trigonometric enclosures.

\subsection*{Seed B: directed sum and rounding}
Divide $[1/2,1]$ into $N_c=2048$ equal intervals with endpoints $t_i=1/2+i/(2N_c)$. Write $d_i^-$ for the rational lower endpoint derivative at $t_i$. The lower sum, including the weak half, is
\[
 \frac12+\frac{1}{2N_c10^{10}}
 \sum_{i=0}^{N_c-1}\left\lfloor 10^{10}
    \min\{1,d_i^-/\beta,d_{i+1}^-/\beta\}\right\rfloor .
\]
For seed A use the same formula with $N_c=16384$ and the consecutive Taylor enclosures above. Unimodality guarantees a lower sum. Including the weak half, the seed B sum is
\[
 \frac{40531170482969}{40960000000000}>0.989530529369>0.9894.
\]
The same trigonometric enclosures check the native slope, the gap between length bands, and the upper mixed root. The table displays exact gap budgets and rounds the coefficient budgets upward to twelve decimal places.
\begin{center}
\begin{tabular}{@{}rrr@{}}\toprule
$Q$&$\sigma\rho-4\varepsilon$&$\sigma\,0.836137(10002/9894)^2$\\\midrule
$10^6$&1.0000045888&0.853670369038\\
$27$&1.00049005&0.995481642306\\\bottomrule
\end{tabular}
\end{center}
The exact comparisons use the rational expressions before rounding, and $4Q^2\varepsilon^2\ge5$ in each row. The two retention sums and these scalar comparisons suffice to reproduce the numerical inputs using rational arithmetic.

\Needspace{16\baselineskip}

\end{document}